\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{paperlink}{RGB}{0,0,114}
\usepackage{enumitem}
\setlist[itemize]{leftmargin=2em,itemsep=0.25em,topsep=0.35em}
\setlist[enumerate]{leftmargin=2.25em,itemsep=0.25em,topsep=0.35em}
\usepackage{fancyhdr}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linktoc=all,
  linkcolor=paperlink,citecolor=paperlink,urlcolor=paperlink,pdfstartview=Fit,
  pdftitle={Rademacher's theorem and rectifiability in codimension one in Carnot groups}}
\numberwithin{equation}{section}
\date{}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{maincorollary}[maintheorem]{Corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\G}{\mathbb G}
\newcommand{\W}{\mathbb W}
\newcommand{\V}{\mathbb V}
\newcommand{\R}{\mathbb R}
\newcommand{\g}{\mathfrak g}
\newcommand{\Leb}{\mathcal L_{\W}}
\newcommand{\Sph}{\mathcal S^{Q-1}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\one}{\mathbf 1}
\newcommand{\grad}{\nabla^{\varphi}\varphi}
\newcommand{\bd}{\partial^*_{\mathrm H}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\supp}{\operatorname{spt}}
\newcommand{\diff}{\mathbin{\triangle}}
\newcommand{\HH}{C^1_{\mathrm H}}
\newcommand{\dvol}{\,d\Leb}
\newcommand{\D}{\mathcal D}
\newcommand{\nuX}{\ip{\nu_E}{X}}
\newcommand{\restr}{\mathbin{\llcorner}}

\title{\bfseries Rademacher's theorem and rectifiability\\ in codimension one in Carnot groups}
\author{}

\begin{document}
\maketitle
\thispagestyle{plain}

\begin{abstract}
\noindent Combining Verzellesi's blow-up theorem with the argument of Franchi, Marchi and Serapioni, we obtain almost everywhere intrinsic differentiability of codimension-one intrinsic Lipschitz graphs in every Carnot group. We identify the perimeter density of the subgraph and express the intrinsic gradient in distributional form on the parameter subgroup. We also prove the equivalence of four countable covering conditions up to a null set. The covering sets may be regular hypersurfaces, intrinsic Lipschitz graphs, reduced boundaries, or sets satisfying a cone property for the interior of a semigroup generated by an open family of horizontal directions.
\end{abstract}

\section{Introduction}

The graph of a Lipschitz function on~$\R^n$ has a tangent plane at almost every point, by Rademacher's theorem. This note concerns the corresponding statement for hypersurfaces of a Carnot group~$\G$, and what it implies for rectifiability.

Let~$\W,\V$ be complementary homogeneous subgroups of~$\G$ with~$\dim\V=1$. The graph of a map~$\varphi\colon\Omega\subset\W\to\V$ is the set~$\{w\varphi(w):w\in\Omega\}$. An intrinsic Lipschitz graph avoids an open cone about~$\V\setminus\{e\}$ translated to each of its points~\cite{FSSC06,FS}. At a point of intrinsic differentiability the graph has a homogeneous tangent subgroup complementary to~$\V$. We give the precise definitions in Section~\ref{sec:prelim}.

The subgraph of a globally defined intrinsic Lipschitz function has locally finite horizontal perimeter. The starting point of this note is the following theorem of Verzellesi. We write~$Q$ for the homogeneous dimension of~$\G$.

\begin{theorem}[{\cite[Theorem~1.1]{Ve}}]\label{thm:V}
Let~$E\subset\G$ have locally finite horizontal perimeter. Then, for~$\mu_E$-almost every~$p\in\G$,
\begin{equation}\label{eq:V}
\one_{\delta_{1/r}(p^{-1}E)}\longrightarrow\one_{H_{\nu_E(p)}}\quad\text{in }L^1_{\mathrm{loc}}(\G)\text{ as }r\downarrow0\,.
\end{equation}
Moreover, there are countably many~$C^1_{\mathrm H}$ hypersurfaces~$S_i$ such that~$\Sph(\partial^*_{\mathrm H}E\setminus\bigcup_iS_i)=0$.
\end{theorem}

Here $\mu_E=|D_{\mathrm H}\one_E|$, $\nu_E$ is the horizontal inner normal, $\bd E$ is the reduced boundary and $H_\nu$ is the open vertical halfspace with inner normal $\nu$. We use spherical Hausdorff measure $\Sph$ for the Carnot--Carath\'eodory distance induced by the chosen horizontal scalar product. In step two the result is due to Franchi, Serapioni and Serra Cassano~\cite{FSSC02}. Marchi~\cite{Mar} treated groups of type~$\star$. Le Donne and Moisala~\cite[Theorem~1.5 and Corollary~1.6]{LM} proved the corresponding rigidity and rectifiability results for a larger class including groups of type~$\diamond$. For arbitrary groups Ambrosio, Kleiner and Le Donne~\cite[Theorem~1.2]{AKLD} obtained the convergence along a sequence of scales at almost every perimeter point. Our proof uses convergence at \emph{all} scales at almost every perimeter point.

\subsection{Differentiability and area}

\begin{maintheorem}\label{thm:main}
Let~$\W$ and~$\V$ be complementary homogeneous subgroups of~$\G$ with~$\dim\V=1$, and let~$\Omega\subset\W$ be open. Every intrinsic Lipschitz map~$\varphi\colon\Omega\to\V$ is intrinsically differentiable at almost every point of~$\Omega$ with respect to the Haar measure of~$\W$.
\end{maintheorem}

The argument is due to Franchi, Marchi and Serapioni~\cite[Theorem~4.3.5]{FMS}, who proved the result for groups of type~$\star$, following the Heisenberg case in~\cite{FSSC11}. Antonelli and Merlo~\cite[Introduction, after Theorem~1.1]{AMr} already noted that the argument extends to groups of type~$\diamond$. We use Theorem~\ref{thm:V} in the same argument and give a direct estimate of the height of the rescaled graph in terms of the volume error. For a PDE proof in the first Heisenberg group see Caravenna, Marconi and Pinamonti~\cite{CMP}. In higher codimension the general statement fails~\cite{JNGV}. Positive results include normal targets~\cite{AM} and all splittings in Heisenberg groups~\cite[Theorem~1.1]{V}.

We next identify the perimeter density of the subgraph. Write~$\V=\exp(\R X)$ and regard~$\varphi$ as a real function. We fix a scalar product on the first layer for which~$X$ is a unit vector orthogonal to the horizontal layer~$\W_1$ of~$\W$. In Corollary~\ref{cor:area} and Section~\ref{sec:area} we use this scalar product for the distance, the cone condition, the normal, the perimeter and the spherical measure. Where~$\varphi$ is intrinsically differentiable, its differential is represented by a vector~$\grad(w)\in\W_1$, the intrinsic gradient. Let~$\Leb$ be the Haar measure of~$\W$ and let~$\Phi(w)=w\exp(\varphi(w)X)$ be the graph map.

\begin{maincorollary}\label{cor:area}
In the adapted scalar product above, let~$\varphi\colon\W\to\R$ have an intrinsic Lipschitz graph with aperture $\beta$ as in~\eqref{eq:lip}. Use $d\Leb(w)\,dt$ for Haar measure in the coordinates $w\exp(tX)$ and set $E=\{w\exp(tX):t<\varphi(w)\}$. The intrinsic gradient has a measurable representative with $\|\grad\|_\infty\le\beta^{-1}$. The following assertions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For~$\Leb$-almost every~$w\in\W$,
\begin{equation*}
\nu_E(\Phi(w))=\frac{\grad(w)-X}{\sqrt{1+\abs{\grad(w)}^2}}\,.
\end{equation*}
\item For every Borel set~$A\subset\W$,
\begin{equation*}
\mu_E(\Phi(A))=\int_A\sqrt{1+\abs{\grad}^2}\,d\Leb\,.
\end{equation*}
\item For every~$Y\in\W_1$ one has~$Y\one_E=\ip{\grad\circ\Phi^{-1}}{Y}\,\Phi_\#\Leb$ as measures on~$\G$.
\item If $Y\in\W_1$ and $s$ is the step of $\G$, then on $\W$ one has
\begin{equation}\label{eq:base}
  \sum_{k=0}^{s-1}(\ad_X^kY)
       \left(\frac{\varphi^{\,k+1}}{(k+1)!}\right)
   =\ip{\grad}{Y}\qquad\text{in }\D'(\W).
\end{equation}
Here $\ad_XY=[X,Y]$ and each $\ad_X^kY$ acts as a left-invariant field on $\W$.
\end{enumerate}
\end{maincorollary}

Part~(iv) defines the distributional intrinsic gradient by differentiating powers of $\varphi$. In step two the left-hand side is $Y\varphi+[X,Y](\varphi^2/2)$. Part~(ii) concerns horizontal perimeter. The corresponding formula for spherical measure contains a metric factor, recalled in Remark~\ref{rem:spher}. Vittone~\cite[Proposition~4.5 and Remark~4.9]{V12} proved that the perimeter is the pushforward of a measure with bounded density in arbitrary Carnot groups. The identification of the density and the distributional equation are known in step two from Di Donato~\cite[Propositions~5.5--5.6 and Theorem~5.7]{DD} and for uniformly intrinsically differentiable functions in all steps from Antonelli, Di Donato, Don and Le Donne~\cite[Proposition~4.10(c)--(d)]{ADDL}.

\subsection{Rectifiability}

We compare coverings by regular hypersurfaces, intrinsic Lipschitz graphs and reduced boundaries with a cone condition motivated by Don, Le Donne, Moisala and Vittone~\cite{DLMV}. The cones need not contain a horizontal direction. For a nonempty open set~$U$ in the first layer let
\begin{equation*}
T(U)=\{\exp(t_1Z_1)\cdots\exp(t_nZ_n):n\ge1,\ Z_i\in U,\ t_i>0\}
\end{equation*}
be the semigroup generated by the directions in~$U$, and let~$C(U)$ be its interior. Dilations preserve both $T(U)$ and $C(U)$. The set $D=\bigcup_{t>0}tU$ spans $V_1$, generates the Lie algebra and satisfies $tD=D$ for $t>0$. Thus $T(U)$ has nonempty interior by~\cite[Proposition~2.26]{BLD}. A set~$\Gamma\subset\G$ has the \emph{cone property} for~$C(U)$ if~$\Gamma\cap p\,C(U)=\emptyset$ for all~$p\in\Gamma$.
We use $\Sph$ as an outer measure and impose no local finiteness assumption on the set being covered.

\begin{maintheorem}\label{thm:rect}
Let~$\Sigma\subset\G$. The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There are countably many~$C^1_{\mathrm H}$ hypersurfaces~$S_i$ with~$\Sph(\Sigma\setminus\bigcup_iS_i)=0$.
\item There are countably many graphs~$\Gamma_i$ of intrinsic Lipschitz maps~$\varphi_i\colon A_i\to\V_i$, where~$A_i\subset\W_i$ is any set and~$\W_i,\V_i$ are complementary homogeneous subgroups with~$\dim\V_i=1$, such that~$\Sph(\Sigma\setminus\bigcup_i\Gamma_i)=0$.
\item There are countably many nonempty open sets~$U_i$ in the first layer and sets~$\Gamma_i$ with the cone property for~$C(U_i)$ such that~$\Sph(\Sigma\setminus\bigcup_i\Gamma_i)=0$.
\item There are countably many sets~$E_i$ of locally finite horizontal perimeter such that~$\Sph(\Sigma\setminus\bigcup_i\partial^*_{\mathrm H}E_i)=0$.
\end{enumerate}
\end{maintheorem}

Franchi, Marchi and Serapioni~\cite[Proposition~4.4.4]{FMS} proved the equivalence of (a) and (b) for groups of type~$\star$. Don, Le Donne, Moisala and Vittone~\cite[Introduction]{DLMV} raised the question for arbitrary groups. See also Antonelli and Merlo~\cite[Theorem~1.1 and the discussion following it]{AMr} for the role of almost everywhere differentiability in the comparison of rectifiability notions. In codimension two the analogous equivalence fails. For instance, the graph $\{(0,y,t,u(t)):y,t\in\R\}$ in $\mathbb H^1\times\R$ constructed by Julia, Nicolussi Golo and Vittone~\cite[Remarks~1--2]{JNGV} has positive $\mathcal H^3$ measure and meets every $\HH$ submanifold of homogeneous dimension three in an $\mathcal H^3$-null set. The dimension restriction matters since the whole graph lies in the regular hypersurface $\{x=0\}$.

Don, Le Donne, Moisala and Vittone~\cite[Theorem~1.5]{DLMV} cover the entire reduced boundary by sets avoiding open cones obtained by shrinking semigroups. Condition~(c) specifies the whole interior $C(U)$ and allows a null remainder. When an open cone contains $\exp(X)$ for some nonzero horizontal $X$, any set avoiding its translates at its own points is already an intrinsic Lipschitz graph~\cite[Remark~5.1]{DLMV}. In the free group of rank two and step three, the interior of the semigroup generated by any closed horizontal halfspace contains no such element~\cite{BLD}, \cite[after Theorem~1.6]{DLMV}. Theorem~\ref{thm:rect} gives a countable covering by intrinsic Lipschitz graphs up to a null set for pieces avoiding this interior. Indeed, take $U$ to be the open horizontal halfspace. Then $C(U)$ lies in the interior of the semigroup generated by the closed halfspace.

For (c) $\Rightarrow$ (d) we form $E=\Gamma C(U)^{-1}$. The semigroup law makes this open set monotone along a horizontal basis and places $\Gamma$ in its essential boundary, independently of Theorem~\ref{thm:V}. Whether an arbitrary nonempty dilation-invariant open cone suffices for (c) $\Rightarrow$ (b) remains open here.

\section{Definitions and known facts}\label{sec:prelim}

\subsection{Notation}

\paragraph{The group.} The Lie algebra of~$\G$ is~$\g=V_1\oplus\dots\oplus V_s$, the dilations are~$\delta_r$, the identity is~$e$, and~$\pi_1(g)\in V_1$ is the first-layer component of~$\exp^{-1}(g)$. We identify elements of~$\g$ with left-invariant vector fields, so the flow of~$Z$ is~$p\mapsto p\exp(sZ)$. We fix a scalar product on~$V_1$ and denote by~$d$ the Carnot--Carath\'eodory distance, by~$B(p,r)$ its balls, by~$\norm g=d(e,g)$ the associated norm, and by~$\abs A$ the Haar measure of~$A\subset\G$. We define $\Sph$ using closed $d$-balls with cost $(\operatorname{diam} B/2)^{Q-1}$ for $Q>1$, and use counting measure for $Q=1$.

\paragraph{Splittings and cones.} Homogeneous subgroups are closed and invariant under all dilations. They are connected, since every point contracts to $e$, and their Lie algebras are graded. Two such subgroups are complementary if each group element has a unique factorisation as a product in the indicated order.

Let $\G=\W\V$ be such a splitting with $\dim\V=1$. Projecting to $V_1$ gives $\pi_1(\W)+\pi_1(\V)=V_1$. We have $\pi_1(\W)=\operatorname{Lie}(\W)\cap V_1=:\W_1$ by grading. This is a proper subspace of $V_1$, since $V_1$ generates $\g$. Thus the graded line $\operatorname{Lie}(\V)$ must be horizontal, say $\R X$, and $V_1=\W_1\oplus\R X$. If $\pi_1(g)=0$, the factorisation $g=w\exp(tX)$ then forces $t=0$. Hence $\operatorname{Lie}(\W)=\W_1\oplus V_2\oplus\cdots\oplus V_s$ is an ideal and $\W$ is normal.

For any given splitting we can arrange $|X|=1$ and $X\perp\W_1$ by choosing the scalar product. The associated distances are bi-Lipschitz equivalent, so null sets and the existence of a positive aperture are unaffected. For all reduced boundaries in Theorem~\ref{thm:rect} we keep a single ambient scalar product.

The map $(w,t)\mapsto w\exp(tX)$ is a diffeomorphism since $t$ is the $X$-coordinate of $\pi_1(w\exp(tX))$ in this direct sum. Conjugation by $\exp(tX)$ on $\W$ has determinant one since $\ad_X$ is nilpotent. Thus $d\Leb\,dt$ gives a Haar measure and $X=\partial_t$ in these coordinates. For $\beta>0$ the set
\begin{equation*}
C_\beta=\{w\exp(tX):w\in\W,\ t>0,\ \norm w<\beta t\}
\end{equation*}
is open and dilation invariant. It is path connected since one may contract $w$ to $e$ by dilations at fixed $t$ and then move along the positive $X$-axis.

\paragraph{Intrinsic Lipschitz functions.} Let~$A\subset\W$, let~$\varphi\colon A\to\R$, and let~$\Gamma_\varphi=\Phi(A)$ be its graph. The function~$\varphi$ is \emph{intrinsic Lipschitz} if there is~$\beta>0$ such that
\begin{equation}\label{eq:lip}
\Gamma_\varphi\cap pC_\beta=\emptyset\qquad\text{for all }p\in\Gamma_\varphi\,.
\end{equation}
The opposite cones $pC_\beta^{-1}$ are excluded as well, by interchanging the two points. This agrees with the usual definition~\cite{FS} up to the aperture. Indeed the union $C_\beta\cup C_\beta^{-1}$ is an open homogeneous neighbourhood of $\V\setminus\{e\}$ in $\G\setminus\{e\}$. Every such neighbourhood contains this union for some $\beta>0$, by normalising $|t|=1$ and using continuity at $\exp(\pm X)$. In general inversion also changes the $\W$-coordinate, since $(w\exp(tX))^{-1}=(\exp(-tX)w^{-1}\exp(tX))\exp(-tX)$.

\paragraph{Intrinsic differentiability.} Let $w_0$ be interior to the domain, $t_0=\varphi(w_0)$ and $p=\Phi(w_0)$. The translated graph $p^{-1}\Gamma_\varphi$ has height
\[
  \varphi^p(w)=\varphi\big(w_0\exp(t_0X)w\exp(-t_0X)\big)-t_0
\]
for $w$ in a neighbourhood of $e$ in $\W$. This follows by factoring $p\,w\exp(tX)$ in the splitting. In particular $\varphi^p(e)=0$. We say that $\varphi$ is intrinsically differentiable at $w_0$ if, for some $a\in\W_1$,
\[
  \varphi^p(w)-\ell_a(w)=o(\norm w),\qquad
  \ell_a(w)=\ip a{\pi_1(w)}\qquad(w\to e).
\]
The graph of $\ell_a$ is the kernel of $g\mapsto\ip{a-X}{\pi_1(g)}$ in the adapted scalar product. Conversely a homogeneous subgroup that is a graph over all of $\W$ is complementary to $\V$, since it meets each coset $w\V$ exactly once. By the splitting argument above it contains $\ker\pi_1$ and its first layer is a linear graph over $\W_1$. Its height therefore equals some $\ell_a$. Testing the expansion on $\exp(rY)$ with $Y\in\W_1$ gives uniqueness. We write $\grad(w_0)=a$.

\paragraph{Perimeter.} A measurable set~$E\subset\G$ has \emph{locally finite horizontal perimeter} if~$Z\one_E$ is a signed Radon measure for every~$Z\in V_1$. Then there are a Radon measure~$\mu_E$ and a Borel map~$\nu_E$ with values in~$V_1$ and~$\abs{\nu_E}=1$ such that
\begin{equation}\label{eq:polar}
Z\one_E=\ip{\nu_E}Z\,\mu_E\qquad\text{for all }Z\in V_1\,.
\end{equation}
The reduced boundary~$\partial^*_{\mathrm H}E$ is the set of points of~$\operatorname{spt}\mu_E$ at which the averages of~$\nu_E$ with respect to~$\mu_E$ over~$B(p,r)$ converge, as~$r\downarrow0$, to a unit vector, denoted by~$\nu_E(p)$. The measure~$\mu_E$ is concentrated on~$\partial^*_{\mathrm H}E$. For a unit vector~$\nu\in V_1$ we set~$H_\nu=\{g\in\G:\ip{\pi_1(g)}\nu>0\}$.
For the concentration assertion see~\cite[Lemma~4.2.5]{FMS}. We work outside a Borel $\mu_E$-null set on which the pointwise normal may be undefined or differ from the Borel representative of the polar vector.

\paragraph{Regular hypersurfaces.} A set~$S\subset\G$ is a~$C^1_{\mathrm H}$ hypersurface if it is locally the zero set of a continuous function~$f$ whose distributional horizontal gradient~$\nabla_{\mathrm H}f$ is continuous and nowhere zero.

\paragraph{The line.} If $Q=1$, then $\W=\{e\}$ and the differential is zero. In the adapted coordinate $t$ the subgraph is a half-line with inner normal $-X$ and perimeter $\Leb(\{e\})$ times the point mass at its endpoint. This proves Theorem~\ref{thm:main} and Corollary~\ref{cor:area}. In Theorem~\ref{thm:rect} each condition amounts to countability. Regular hypersurfaces are discrete, and reduced boundaries are locally finite by the one-dimensional structure of sets of locally finite perimeter. Each graph has at most one point. So does every piece in (c), since $C(U)$ contains a ray. Conversely, singletons give all four coverings, using a half-line for (d) and $U=(0,\infty)$ for (c). Henceforth $Q>1$.

\subsection{Known facts}

We use the following results in arbitrary Carnot groups.
\begin{enumerate}[label=\textup{(F\arabic*)},leftmargin=2.75em]
\item\label{F:ext} Intrinsic Lipschitz functions are continuous~\cite{FS}. In our splitting each such function on an arbitrary subset $A\subset\W$ has an intrinsic Lipschitz extension to $\W$~\cite[Proposition~3.4]{V12}. The Borel-domain version~\cite[Theorem~2.3.10]{FMS} also suffices. Apply it on a countable dense subset of $A$ and use continuity of the extension and the original function on $A$.
\item\label{F:per} The subgraph $E$ of an intrinsic Lipschitz function on $\W$ has locally finite horizontal perimeter~\cite[Theorem~4.2.9]{FMS}. Equivalently, apply~\cite[Corollary~4.6]{V12} on bounded open subsets of $\W$ exhausting the base. Inside each corresponding open cylinder the restricted and full subgraphs agree. Moreover,
\begin{equation}\label{eq:push}
 \Phi_\#\Leb=-X\one_E=-\nuX\,\mu_E .
\end{equation}
Indeed, for $\psi\in C^\infty_c(\G)$, integrating $\partial_t\psi(w\exp(tX))$ over $t<\varphi(w)$ gives $\psi(\Phi(w))$. Compare~\cite[Lemma~4.2.10]{FMS}, with the outward normal there.
\item\label{F:appr} For a global intrinsic Lipschitz graph, convergence in $L^1_{\rm loc}$ of the rescaled subgraph indicators to the indicator of the subgraph of $\ell_a$ at $\Phi(w_0)$ implies intrinsic differentiability at $w_0$ with gradient $a$~\cite[Definition~4.1.3 and Theorem~4.1.6]{FMS}.
\item\label{F:C1} Every $\HH$ hypersurface is locally an intrinsic Lipschitz graph for a suitable one-dimensional target~\cite{FSSC03}, \cite[Theorem~4.4.2]{FMS}.
\item\label{F:ess} Let $\partial^{\rm ess} E$ consist of the points where $E$ has neither density zero nor density one. For every set $E$ of locally finite horizontal perimeter,
\begin{equation}\label{eq:ess}
  \Sph(\partial^{\rm ess} E\setminus\bd E)=0
\end{equation}
by~\cite[Theorem~4.2.6]{FMS} or~\cite[Theorem~4.2]{DV}. Hausdorff and spherical Hausdorff measures of the same dimension have the same null sets.
\end{enumerate}

\section{Differentiability and area}\label{sec:area}

We include a direct proof of the implication in~\ref{F:appr}. A point of the graph far from the limiting plane forces a lower bound for the volume of the symmetric difference.

\begin{lemma}\label{lem:height}
Let $b>0$. Suppose $F\subset\G$ is measurable and both $F$ and its complement have volume at least $b\,u^Q$ in every ball $B(q,u)$ centred on a set $S$, for $0<u\le1$. For any unit $\nu\in V_1$ and $q\in S\cap B(e,1)$ one has
\begin{equation}\label{eq:height}
 |\ip{\pi_1(q)}{\nu}|\le 2 b^{-1/Q}
       |(F\diff H_\nu)\cap B(e,2)|^{1/Q}.
\end{equation}
\end{lemma}
\begin{proof}
The homomorphism $h_\nu(g)=\ip{\pi_1(g)}{\nu}$ is $1$-Lipschitz by integration along horizontal curves. Put $a=|h_\nu(q)|\le 1$. The case $a=0$ is immediate. Otherwise $B(q,a/2)\subset B(e,2)$ lies on one side of $\partial H_\nu$. In that ball the symmetric difference contains one of the two phases, of volume at least $b(a/2)^Q$.
\end{proof}

\begin{lemma}\label{lem:limit}
Let $\varphi$ be as in Corollary~\ref{cor:area} and let $p=\Phi(w_0)$. If $\one_{E_r}\to\one_{H_\nu}$ in $L^1_{\rm loc}$ as $r\downarrow0$, with $E_r=\delta_{1/r}(p^{-1}E)$ and $|\nu|=1$, then $\ip\nu X<0$ and $\varphi$ is intrinsically differentiable at $w_0$, with
\begin{equation}\label{eq:a}
 a=\grad(w_0)=\frac{\nu-\ip\nu X X}{-\ip\nu X},\qquad |a|\le\beta^{-1}.
\end{equation}
\end{lemma}
\begin{proof}
The complement of the graph is the union of the open subgraph and the open strict epigraph. For every $q\in\Gamma_\varphi$ the connected set $qC_\beta$ misses the graph and contains $q\exp(tX)$ for $t>0$. Hence $qC_\beta\subset\G\setminus E$ and, by the same reasoning, $qC_\beta^{-1}\subset E$. These inclusions hold at all points of the rescaled graph for $E_r$. By left translation and dilation, both phases in every $B(q,u)$ centred on the rescaled graph have volume at least $bu^Q$, where $b=\min\{|C_\beta\cap B(e,1)|,|C_\beta^{-1}\cap B(e,1)|\}>0$.

Since $e\in\partial E_r$, the open cone $C_\beta$ misses $E_r$ for every $r$. Local $L^1$ convergence gives $|C_\beta\cap H_\nu|=0$. This open intersection must be empty. A zero of $h_\nu$ inside $C_\beta$ would also be impossible, since $h_\nu$ is a nonzero linear functional in exponential coordinates. Thus $h_\nu<0$ on $C_\beta$. Taking $\exp X$ gives $\ip\nu X<0$. For the vector $a$ defined by the quotient in~\eqref{eq:a}, $H_\nu$ is the strict subgraph of $\ell_a$. Taking $\exp(Y)\exp(X)\in C_\beta$ for $Y\in\W_1$, $|Y|<\beta$, gives $\ip aY<1$. Thus $|a|\le1/\beta$.

Choose $\rho>0$ such that $v\exp(\pm X)\in C_\beta\cup C_\beta^{-1}$ whenever $v\in\W$ and $\norm v<\rho$. For $w\ne e$ put $t=\varphi^p(w)$ and $g=w\exp(tX)$. If $t\ne0$, then $\delta_{1/|t|}g$ avoids both cones, so $\norm w/|t|\ge\rho$. Thus $|t|\le M\norm w$ with $M=1/\rho$, also for $t=0$. Take $r=2(1+M)\norm w$, so $q=\delta_{1/r}g\in\partial E_r\cap B(e,1)$. As $w\to e$, \eqref{eq:height} gives
\[
  \frac{|\ip{\nu}X|}{r}\,|\varphi^p(w)-\ell_a(w)|
     =|h_\nu(q)|\le 2 b^{-1/Q}|(E_r\diff H_\nu)\cap B(e,2)|^{1/Q}
     \longrightarrow0.
\]
Since $\ip{\nu}X\ne0$ and $r$ is proportional to $\norm w$, this is the required first-order expansion.
\end{proof}

The bound in~\eqref{eq:a} is sharp when $\W_1\ne\{0\}$. For $|a|=1/\beta$ the graph of $\ell_a$ is a subgroup disjoint from $C_\beta$, since $\ell_a(w)\le \norm w/\beta$. It therefore satisfies~\eqref{eq:lip} with this aperture and has intrinsic gradient $a$ everywhere.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By~\ref{F:ext} extend $\varphi$ to $\W$. The formula for $\varphi^p$ shows that this leaves differentiability at interior points unchanged. By~\ref{F:per} the extended subgraph has locally finite horizontal perimeter. Choose a Borel $\mu_E$-null set $N$ containing $\G\setminus\bd E$ and the exceptional points for~\eqref{eq:V} and for the identification of the polar vector with the pointwise normal. Then $\Leb(\Phi^{-1}(N))=0$ by~\eqref{eq:push}. Lemma~\ref{lem:limit} now applies at $\Phi(w)$ for every $w\notin\Phi^{-1}(N)$. This step uses only $\Phi_\#\Leb\ll\mu_E$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:area}]
Take $N$ as above. Write $c=-\nuX$. The quotient in~\eqref{eq:a}, composed with $\Phi$ off $\Phi^{-1}(N)$ and set to zero on $\Phi^{-1}(N)$, gives a Borel representative of $\grad$ bounded by $\beta^{-1}$. On $\Gamma_\varphi\setminus N$ we have
\[
  \nu_E(\Phi(w))=c(\Phi(w))(\grad(w)-X),\qquad
  c(\Phi(w))=(1+|\grad(w)|^2)^{-1/2}.
\]
This proves (i). The perimeter is supported on $\partial E=\Gamma_\varphi$, so $c\ge(1+\beta^{-2})^{-1/2}$ at $\mu_E$-almost every point. In particular $\mu_E\ll\Phi_\#\Leb$ by~\eqref{eq:push}. Thus, for nonnegative Borel $f$,
\[
  \int f\,d\mu_E=\int_{\W} f(\Phi(w))\sqrt{1+|\grad(w)|^2}\dvol(w)
\]
by integrating $f/c$ on the good set in~\eqref{eq:push}. The graph map is a homeomorphism onto a closed set, proving (ii) for every Borel $A$. For $Y\in\W_1$, \eqref{eq:polar} and $Y\perp X$ give $Y\one_E=\ip{\grad\circ\Phi^{-1}}Y\,c\,\mu_E$, which is (iii) by~\eqref{eq:push}.

To prove (iv), in the coordinates $(w,t)$ the field $Y$ has no $t$-component and acts on the first variable as
\[
 Y_t=\operatorname{Ad}_{\exp(tX)}Y
      =\sum_{k=0}^{s-1}\frac{t^k}{k!}\ad_X^kY.
\]
Indeed, $w\exp(tX)\exp(uY)=w\exp(uY_t)\exp(tX)$. Each $\ad_X^kY$ belongs to $\operatorname{Lie}(\W)$ by normality and is divergence free for Haar measure since $\W$ is unimodular. For $\psi\in C_c^\infty(\W)$ take $\chi\in C_c^\infty(\R)$ equal to one on an interval containing $0$ and $\varphi(\supp\psi)$. Testing (iii) against $\psi(w)\chi(t)$ gives
\[
  \int_\W\psi\,\ip{\grad}Y\dvol
  =-\int_\W\int_{-\infty}^{\varphi(w)}
       \chi(t)Y_t\psi(w)\,dt\dvol(w).
\]
The integrand is compactly supported. The part from $-\infty$ to $0$ vanishes by Fubini since $\int_\W Y_t\psi\dvol=0$ for every $t$. On the remaining oriented interval $\chi=1$ wherever $Y_t\psi$ may be nonzero, including when $\varphi(w)<0$. Hence
\begin{align*}
 \int_\W\psi\,\ip{\grad}Y\dvol
  &=-\int_\W\int_0^{\varphi(w)}Y_t\psi(w)\,dt\dvol(w)\\
  &=-\sum_{k=0}^{s-1}\int_\W
    \frac{\varphi^{\,k+1}}{(k+1)!}(\ad_X^kY)\psi\dvol .
\end{align*}
This is~\eqref{eq:base}, with no separate differentiability assumption on powers of $\varphi$.
\end{proof}

\newpage
\begin{remark}\label{rem:spher}
For the graph in Corollary~\ref{cor:area}, the two cones give positive lower densities of both phases at every graph point. Thus $\Sph(\Gamma_\varphi\setminus\bd E)=0$ by~\eqref{eq:ess}. By Theorem~\ref{thm:V} the reduced boundary is rectifiable, so Magnani's area formula~\cite[Theorem~1.2]{Mag} gives
\[
  \mu_E=\sigma_d(\nu_E)\,\Sph\restr\bd E .
\]
For the local version see~\cite[(1.2) and Section~2.2]{Ve}. Indeed, $E\cap B(e,R)$ has finite perimeter for almost every $R$. Inside $B(e,R)$ the perimeter, reduced boundary and normal agree with those of $E$, so we may let such radii tend to infinity.

To specify the normalisation, extend the scalar product to $\g$ with orthogonal layers and write $dg=\lambda\,d\mathcal L^n$ in orthonormal exponential coordinates, where $n=\dim\G$ and $dg=d\Leb\,dt$. With $N_\nu=\ker h_\nu$, $h_\nu(g)=\ip{\pi_1(g)}{\nu}$, the factor is
\[
 \sigma_d(\nu)=\lambda\max_{z\in\overline B(e,1)}
   \mathcal H^{n-1}_{\rm eucl}\big(N_\nu\cap\overline B(z,1)\big)
\]
by~\cite[Definition~2.2]{Mag}. The factor $\lambda$ accounts for the scaling of perimeter with Haar measure. Taking $z=e$ gives positivity. The section volumes are upper semicontinuous in $(\nu,z)$ by rotating the planes locally to a fixed plane and applying the reverse Fatou inequality to the indicators of closed balls in a common compact set. Maximisation over the compact set of centres preserves upper semicontinuity. Thus $\sigma_d$ is finite and Borel. Integrating $\one_{\Phi(A)}/\sigma_d(\nu_E)$ against $\mu_E$ now gives, for every Borel $A\subset\W$,
\[
 \Sph(\Phi(A))=\int_A
 \frac{\sqrt{1+|\grad(w)|^2}}{\sigma_d(\nu_E(\Phi(w)))}\dvol(w).
\]
No direction independence of $\sigma_d$ is required.
\end{remark}

\section{Rectifiability}\label{sec:rect}

We prove the cycle (a) $\Rightarrow$ (b) $\Rightarrow$ (c) $\Rightarrow$ (d) $\Rightarrow$ (a). The only step of this cycle requiring Theorem~\ref{thm:V} is the last one.

\begin{lemma}\label{lem:controls}
Let $\mathcal O$ be a dilation-invariant open subset of $\G$ containing $\exp X$, where $X\in V_1\setminus\{0\}$. There is an open neighbourhood $U$ of $X$ in $V_1$ with $T(U)\subset\mathcal O$.
\end{lemma}
\begin{proof}
Choose an orthonormal frame of $V_1$ and use exponential coordinates. If $g=\prod_{i=1}^n\exp(t_i Z_i)$ with $t_i>0$ and $|Z_i-X|<\eta<\min\{1,|X|\}$, put $T_0=\sum_i t_i$. After dilation by $1/T_0$ the product is the endpoint at time one of a curve $\gamma$ from $e$ with piecewise constant horizontal control $u$ equal to $Z_i$ for a duration $t_i/T_0$. Write $\xi(t)=\exp(tX)$. Both paths lie in the closed ball of radius $|X|+1$. Let $A(x)$ have as columns the coordinate vectors of the horizontal frame. On a compact Euclidean ball containing both paths, $\|A\|\le M$ and $\|A(x)-A(y)\|\le L|x-y|_{\rm eucl}$, with $M,L$ depending only on the frame and $X$. Since
\[
 \dot\gamma-\dot\xi=A(\gamma)(u-X)+(A(\gamma)-A(\xi))X
 \quad\text{a.e.},
\]
integration gives, for $K=\max\{M,L|X|\}$ independent of the segments,
\[
 |\gamma(t)-\xi(t)|_{\rm eucl}
 \le K\eta+ K\int_0^t|\gamma(\tau)-\xi(\tau)|_{\rm eucl}\,d\tau
 \qquad(0\le t\le1).
\]
Gronwall's inequality gives $|\gamma(1)-\exp X|_{\rm eucl}\le K e^K\eta$. Choose $\eta$ so small that the closed Euclidean ball of this radius about $\exp X$ lies in $\mathcal O$. Dilation invariance then gives $g\in\mathcal O$ for $U=B_{V_1}(X,\eta)$.
\end{proof}

\newpage
\begin{proof}[Proof of Theorem~\ref{thm:rect}]
\emph{(a) implies (b).} By~\ref{F:C1} each regular hypersurface is locally an intrinsic Lipschitz graph. Second countability gives a countable cover by these graph patches.

\emph{(b) implies (c).} For each graph in (b) apply Lemma~\ref{lem:controls} with $\mathcal O=C_\beta$ from~\eqref{eq:lip} and with $X$ generating its target subgroup. Since $C(U)\subset T(U)\subset C_\beta$, the graph satisfies (c) on its given domain.

\emph{(c) implies (d).} Fix a nonempty piece $\Gamma$ as in (c) and write $T=T(U)$ and $C=C(U)$. The cone property forces $e\notin C$. For every $g\in T$, both $gC$ and $Cg$ are open subsets of $T$, whence
\begin{equation}\label{eq:absorb}
 TC\subset C,\qquad CT\subset C,\qquad CC\subset C .
\end{equation}
Set $E=\bigcup_{p\in\Gamma}pC^{-1}$. This union is open even if $\Gamma$ is not measurable.

For $Z\in U$ and $t>0$ we have $\exp(tZ)\in T$. By~\eqref{eq:absorb},
\[
 C^{-1}\exp(-tZ)=(\exp(tZ)C)^{-1}\subset C^{-1},
 \qquad E\exp(-tZ)\subset E .
\]
Thus $\one_E(g\exp(tZ))\le\one_E(g)$. For $\psi\in C^\infty_c(\G)$, $\psi\ge0$, right invariance of Haar measure gives
\[
  \langle Z\one_E,\psi\rangle
   =-\int_E Z\psi\,dg
   =\lim_{t\downarrow0}\int_\G
    \frac{\one_E(g\exp(tZ))-\one_E(g)}{t}\,\psi(g)\,dg
   \le 0 .
\]
Indeed, changing variables replaces the difference quotient by $[\psi(g\exp(-tZ))-\psi(g)]/t$ integrated on $E$. For $0<t\le1$ it is bounded by $\|Z\psi\|_\infty$, has support in the compact set $(\supp\psi)\exp([0,1]Z)$ and converges to $-Z\psi(g)$. Hence $-Z\one_E$ is a positive Radon measure. Since the open set $U$ contains a basis of $V_1$, $E$ has locally finite horizontal perimeter. Compare~\cite[Proposition~2.29]{BLD}.

For each $p\in\Gamma$ we have $pC^{-1}\subset E$. Also $pC\cap E=\emptyset$. Indeed, $pg=p'h^{-1}$ with $p'\in\Gamma$ and $g,h\in C$ would imply $p'=pgh\in pC$ by~\eqref{eq:absorb}, contradicting the cone property. The cones $C$ and $C^{-1}$ are open, nonempty and dilation invariant. Consequently, for every $p\in\Gamma$ and $r>0$,
\[
  \min\big\{|B(p,r)\cap E|,\,|B(p,r)\setminus E|\big\}
   \ge r^Q\min\big\{|C\cap B(e,1)|,\,|C^{-1}\cap B(e,1)|\big\}>0 .
\]
Thus $\Gamma\subset\partial^{\rm ess}E$, and~\eqref{eq:ess} gives $\Sph(\Gamma\setminus\bd E)=0$. Countable subadditivity of outer measure now gives (d), without any measurability assumption on the pieces.

\emph{(d) implies (a).} Apply the second assertion of Theorem~\ref{thm:V} to each $E_i$. The uncovered set is contained in the union of the original null remainder and countably many $\Sph$-null sets.
\end{proof}

\paragraph{AI use statement.} ChatGPT and Claude were used to help develop and check mathematical arguments, including the volume-to-height estimate, the distributional identity in Corollary~\ref{cor:area} and the cone argument in Theorem~\ref{thm:rect}. They were also used to check references, to revise the English text and the \LaTeX{} source and to draft the file.

\end{document}